\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{array,booktabs}
\usepackage{microtype}
\usepackage[a4paper,left=29mm,right=29mm,top=27mm,bottom=28mm]{geometry}
\usepackage{xcolor}
\usepackage{hyperref}
\hypersetup{
  colorlinks=true,
  linkcolor=black,
  citecolor=black,
  urlcolor=black,
  pdftitle={A note on tropical convexity},
  pdfauthor={Hernandez Juan}
}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\allowdisplaybreaks[1]
\title[A note on tropical convexity]{A note on tropical convexity}
\author{Hernandez Juan}
\date{November 19, 2026}

\begin{document}
\begin{abstract}
We prove that the tropicalization of the regular function
$h=(x_1^2+x_2^2+x_3^2)/(x_1x_2x_3)$ on the coefficient-free Markov
cluster threefold is not min-convex. This disproves Conjecture~8.11 of
Gross, Hacking, Keel, and Kontsevich.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:introduction}

Tropical convexity relates regular functions on a log Calabi--Yau variety to
the piecewise linear geometry of its tropicalization.  On an algebraic torus,
the value of a Laurent polynomial at a monomial valuation is the minimum
of the linear functions defined by its exponents.  For a cluster variety,
every seed gives such a torus
chart, while mutation changes the linear structure.  Scattering diagrams
provide compatible paths, called broken lines, on which one can test an
intrinsic convexity condition.

Fomin and Zelevinsky introduced cluster algebras as an algebraic approach to
dual canonical bases and total positivity \cite{FZ02}.  Their mutation rules
generate overlapping Laurent coordinate systems.  Fock and Goncharov
constructed subtraction-free coordinate atlases on moduli spaces of local
systems and used points over tropical semifields to describe lamination
spaces \cite{FG06}.  Mutation identifies these tropical spaces by
piecewise linear maps; their addition laws depend on the seed.

Gross, Hacking and Keel interpreted mutations through elementary
transformations of toric blowups and described the associated
$\mathcal X$ and principal-coefficient cluster varieties up to codimension
two \cite{GHK15a}.  Their mirror construction for log Calabi--Yau surfaces
uses scattering diagrams to correct toric gluings and broken lines to
construct theta functions \cite{GHK15b}.  Gross, Hacking, Keel and
Kontsevich subsequently developed this construction for cluster varieties
in arbitrary dimension \cite{GHKK18}.  Their theta functions extend cluster
monomials and give canonical bases under geometric hypotheses.  The
multiplication of theta functions also connects tropical convex sets with
graded algebras and compactifications.

For the minimum convention, a piecewise linear function is
\emph{min-convex} along broken lines if its derivative on their directed
velocity vectors is nonincreasing.  Equivalently, the differential evaluated
on the successive monomial exponents is nondecreasing, since those exponents
are the negatives of the velocity vectors
\cite[Definition~8.2]{GHKK18}.
For a regular function $f$, write $f^{\mathrm{trop}}(v)=v(f)$, where $v$ is
a point of the geometric tropicalization viewed as a valuation.
Gross, Hacking, Keel and Kontsevich conjectured that every nonzero regular
function on a log Calabi--Yau manifold with maximal boundary has a min-convex
tropicalization \cite[Conjecture~8.11]{GHKK18}.\footnote{The conjecture is
numbered 8.12 in arXiv:1411.1394v2.  References to \cite{GHKK18} in this
note use the published numbering.}
They proved the assertion for global monomials
\cite[Proposition~8.13]{GHKK18}.  Ordinary min-convexity in each seed follows
from the Laurent polynomial expression of a regular function.  The conjecture
requires the corresponding inequality also at the bends prescribed by the
scattering diagram.

The surface case was studied by Mandel while the cluster theta construction
was being developed.  In the positive Looijenga setting, where an affine
surface occurs in the deformation class, he identified convexity along broken
lines with convexity in every seed.  Among integral piecewise linear
functions, this condition characterizes tropicalizations of regular functions
\cite[Theorem~4.20]{Man16}.  His
Lemma~4.17 compares the differential formulations of convexity, and
Remark~4.21 discusses extensions beyond the positive case.  In
Conjectures~4.23 and~4.25 of the same paper, he proposed the corresponding
seedwise criterion in higher dimension and restated the regular-function
conjecture of Gross, Hacking, Keel and Kontsevich.

Davison and Mandel proved strong positivity for quantum theta bases and constructed the
$\mathcal X$ scattering diagram directly in its charge lattice
\cite{DM21}.  Their comparison with the principal-coefficient construction
identifies its classical limit with the theta functions of
\cite{GHKK18}.  Cheung, Magee and N\'ajera Ch\'avez proved that the positive
sets used in the compactification construction are precisely the closed
sets convex along broken lines \cite[Theorem~1.2]{CMN22}.  This provides a
geometric criterion for the closure of the corresponding graded spaces of
theta functions under multiplication.

Keel and Yu constructed mirror algebras for smooth affine log Calabi--Yau
varieties containing an algebraic torus by counting non-archimedean analytic
disks \cite{KY23}.  Their convexity lemma gives the regular-function
convexity statement in that setting, and their cluster comparison identifies
broken lines with the spines of the relevant analytic curves
\cite[Lemma~15.6 and \S21]{KY23}.  The comparison theorems carry geometric
hypotheses; for example, Theorem~1.19 assumes that the affinization of the
$\mathcal X$ variety is smooth and that the canonical map to it is an open
immersion.

In recent preprints, Fr\'ias-Medina and Magee prove the equivalence of the
min-convex and decreasing conditions of \cite{GHKK18}, together with
analogues of classical results in convex geometry
\cite[\S4.2]{FM26}.  Cheung, Magee, Mandel and Muller prove valuative
independence and theta reciprocity under finiteness hypotheses; their
convexity result for tropical theta functions applies along broken line
segments contained in the locus
where the tropical value is finite \cite[Proposition~5.20]{CMMM26}.
Keel, White and Yu extend the non-archimedean disk construction and establish
convexity results under their standing geometric hypotheses, including a
proper exhaustion \cite[Assumption~1.1 and \S14]{KWY26}.

We use the coefficient-free Markov cluster threefold.  Over $\mathbb C$, set
\begin{equation}\label{eq:variety}
\begin{aligned}
R&=\mathbb C[x_1,x_2,x_3,h]/
 (x_1^2+x_2^2+x_3^2-hx_1x_2x_3),\\
\Sigma&=\{x_1=x_2=x_3=0\}\subset\operatorname{Spec}R,\qquad
U_0=\operatorname{Spec}R\setminus\Sigma,\\
V&=U_0\setminus\bigcup_{i=1}^3\{h=x_i=0\}.
\end{aligned}
\end{equation}
On the initial torus the coordinate $h$ is
\begin{equation}\label{eq:markov_function}
h=\frac{x_1^2+x_2^2+x_3^2}{x_1x_2x_3}.
\end{equation}
Zhou studies this mutation-invariant function in \cite[\S5.3]{Zho20}.

\begin{theorem}\label{thm:main}
The variety $V$ in \eqref{eq:variety} is the coefficient-free Markov
$\mathcal A$ cluster variety.  It is a smooth nonaffine log Calabi--Yau
threefold with maximal boundary.  The nonzero regular function
$h\in\Gamma(V,\mathcal O_V)$ has tropicalization which is not min-convex.
Consequently, Conjecture~8.11 of \cite{GHKK18} is false.
\end{theorem}

The proof combines an explicit projective log Calabi--Yau model with a
single broken line.  Gross, Hacking, Keel and Siebert computed the relevant
cubic-surface wall function in \cite[Proposition~2.4 and (2.2)]{GHKS22}.
We transport that formula through the toric comparison of \cite{GHK15b},
keeping six independent incoming variables before specializing to the three
Markov variables.  The resulting wall has a term that changes the directional
derivative of $h^{\mathrm{trop}}$ from $1$ to $2$ along a directed broken
line.  Section~\ref{sec:geometry} proves the geometric assertions;
Sections~\ref{sec:scattering} and~\ref{sec:wall} establish the scattering
formula; Section~\ref{sec:counterexample} constructs the broken line and
proves the theorem.

\section{The Markov threefold}\label{sec:geometry}

The coefficient-free Markov seed has three mutable vertices and exchange
matrix
\begin{equation}\label{eq:markov_matrix}
B=\begin{pmatrix}
0&2&-2\\
-2&0&2\\
2&-2&0
\end{pmatrix}.
\end{equation}
Write
\[
G=x_1^2+x_2^2+x_3^2-hx_1x_2x_3.
\]

\begin{proposition}\label{prop:cluster_model}
The ring $R$ is a normal domain of dimension three, with singular locus
$\Sigma$. The variety $V$ is the smooth, nonaffine Markov
$\mathcal A$-cluster variety, and
\[
\Gamma(V,\mathcal O_V)=R.
\]
The function $h$ is nonzero and regular on $V$ and has the same Laurent
expression in every seed.
\end{proposition}

\begin{proof}
The coefficients of $G$, viewed as a polynomial in $h$ over
$\mathbb C[x_1,x_2,x_3]$, are coprime: none of the variables $x_i$ divides
$x_1^2+x_2^2+x_3^2$. Thus $G$ is primitive. It is linear and nonconstant
over $\mathbb C(x_1,x_2,x_3)$, hence irreducible there. Gauss's lemma
makes $G$ irreducible, and therefore prime, in the unique factorization
domain $\mathbb C[x_1,x_2,x_3,h]$. Consequently $R$ is a domain of
dimension three.

If all $x_i$ are nonzero, then $\partial G/\partial h=-x_1x_2x_3\ne0$.
If exactly one coordinate, say $x_i$, vanishes, then for either remaining
index $j$ the derivative $\partial G/\partial x_j$ equals $2x_j\ne0$.
If two coordinates vanish, $G=0$ forces the third to vanish. All four
partial derivatives vanish on $\Sigma$. This proves that the singular
locus is precisely $\Sigma\simeq\mathbb A^1$ and that $U_0$ and $V$ are
smooth. The hypersurface ring $R$ is Cohen--Macaulay, so it satisfies
Serre's condition $S_2$. Its singular locus has codimension two, giving
$R_1$. Serre's criterion therefore proves normality.

Mutation at vertex $1$ reverses the incident entries of $B$ and changes
the remaining upper triangular entry from $2$ to $2-2\cdot2=-2$.
Thus $\mu_1(B)=-B$. Cyclic symmetry gives the same result at vertices
$2$ and $3$. The matrix mutation rule also gives
$\mu_i(-B)=-\mu_i(B)$. Every seed consequently has matrix $B$ or $-B$,
and every exchange relation is
\begin{equation}\label{eq:markov_exchange}
x_i x_i'=x_j^2+x_k^2,
\qquad \{i,j,k\}=\{1,2,3\}.
\end{equation}

Define polynomial maps $\sigma_i$ on $\operatorname{Spec}R$ by
\begin{equation}\label{eq:vieta_involutions}
\begin{aligned}
\sigma_i^*(x_i)&=hx_jx_k-x_i,&
\sigma_i^*(x_j)&=x_j,\\
\sigma_i^*(x_k)&=x_k,&
\sigma_i^*(h)&=h.
\end{aligned}
\end{equation}
The identity
\[
(hx_jx_k-x_i)^2-h(hx_jx_k-x_i)x_jx_k
=x_i^2-hx_ix_jx_k
\]
shows that $\sigma_i$ preserves $G$. Applying its coordinate formula
twice gives the identity, so $\sigma_i$ is an automorphism. In $R$,
\[
x_i\sigma_i^*(x_i)=hx_1x_2x_3-x_i^2=x_j^2+x_k^2.
\]
It therefore realizes the exchange
\eqref{eq:markov_exchange}. The maps preserve $\Sigma$. On $h=0$ each
map changes only one coordinate's sign, so they also preserve the union
of the deleted loci $\{h=x_i=0\}$ and hence preserve $V$.

The initial torus
\[
T_0=\{x_1x_2x_3\ne0\}\subset\operatorname{Spec}R
\]
is isomorphic to $(\mathbb C^*)^3$, because its equation uniquely gives
$h=(x_1^2+x_2^2+x_3^2)/(x_1x_2x_3)$. Every seed torus is an open image
of $T_0$ under a word in the $\sigma_i$. A point of $U_0$ has at most
one zero coordinate. If $x_i=0$ at a point of $V$, then $h\ne0$ and
$x_jx_k\ne0$, so $\sigma_i^*(x_i)=hx_jx_k\ne0$ there. Such a point
belongs to $\sigma_i(T_0)$. Hence
\begin{equation}\label{eq:four_tori}
V=T_0\cup\sigma_1(T_0)\cup\sigma_2(T_0)\cup\sigma_3(T_0),
\end{equation}
and this is also the union of all seed tori. Equivalently, a point with
$h=x_i=0$ retains a zero coordinate under every mutation and belongs to
none of these tori.

Their open embeddings realize the maximal-open gluing used for cluster
varieties in \cite[Proposition~2.4]{GHK15a}. Indeed, on the intersection
of two torus images the rational cluster transition is an isomorphism.
Conversely, suppose that transition extends to an isomorphism on an
open subset of the source torus. Its source embedding and its composition
with the target embedding are morphisms to $\operatorname{Spec}R$ which
agree on a dense open subset. Since $\operatorname{Spec}R$ is separated,
they agree throughout that open subset. Its image therefore belongs to
the intersection of the two torus images. Thus these intersections are
exactly the maximal isomorphism loci, proving the assertion about the
full cluster variety.

The equations $h=x_i=0$ in $U_0$ describe the two disjoint curves
\[
h=x_i=0,\qquad x_j=\pm\sqrt{-1}\,x_k,\qquad x_k\ne0.
\]
Each is isomorphic to $\mathbb C^*$. Curves belonging to distinct
indices cannot intersect, since that would give two zero coordinates.
Thus $U_0\setminus V$ consists of six curves of codimension two.

Every $\sigma_i$ fixes $h$. If $(x_{1;s},x_{2;s},x_{3;s})$ denotes the
coordinates in any seed $s$, applying the corresponding mutation word
gives
\begin{equation}\label{eq:h_every_seed}
h=\frac{x_{1;s}^2+x_{2;s}^2+x_{3;s}^2}
        {x_{1;s}x_{2;s}x_{3;s}}.
\end{equation}
The coordinate $h$ restricts to a global regular function on $V$ and is
nonzero, as its value at $(x_1,x_2,x_3)=(1,1,1)$ is $3$.
The complement of $V$ in the normal affine scheme $\operatorname{Spec}R$
has codimension two. Extension of regular functions across such a
complement gives $\Gamma(V,\mathcal O_V)=R$. The canonical morphism
from $V$ to its affinization is consequently the open inclusion
$V\subset\operatorname{Spec}R$, which omits the nonempty line $\Sigma$.
An affine scheme is isomorphic to its affinization, so $V$ is nonaffine.
\end{proof}

\begin{proposition}\label{prop:logcy}
The variety $V$ is a log Calabi--Yau threefold with maximal boundary.
More precisely, there is a smooth projective threefold $Y$ and a reduced
simple normal crossings divisor $D$ such that
\[
K_Y+D\sim0,\qquad Y\setminus D\simeq U_0,
\]
and $D$ has a zero-dimensional stratum.
\end{proposition}

\begin{proof}
Use homogeneous coordinates $[X_1:X_2:X_3:W]$ on $\mathbb P^3$.
On $W\ne0$ write $x_i=X_i/W$.
Blow up $o=[0:0:0:1]$, obtaining the smooth toric threefold $Y_0$.
Let $D_0$ be its reduced toric boundary: the strict transforms of the
four coordinate hyperplanes together with the exceptional divisor $E_0$.
Then $K_{Y_0}+D_0\sim0$.

For each cyclic permutation $(i,j,k)$ of $(1,2,3)$, consider the lines
\[
C_i^{\pm}=\{X_i=0,\ X_j=\pm\sqrt{-1}\,X_k\}\subset\mathbb P^3.
\]
Two distinct lines in this list intersect only at $o$, and their tangent
directions there are distinct. Their strict transforms in $Y_0$ are
therefore disjoint smooth projective curves. Each lies in the strict
transform of $X_i=0$ and meets $E_0$ and the strict transform of $W=0$
transversely, at one point on each. These points lie on exactly two
components of $D_0$. For example, in the blowup chart
\[
x_1=a,\qquad x_2=ab,\qquad x_3=ac,
\]
the strict transforms of the two lines with $x_2=0$ are
$b=0$, $c=\pm\sqrt{-1}$, while $E_0$ is $a=0$.
This verifies transversality at $E_0$. At infinity the same two lines
meet $[1:0:\pm\sqrt{-1}:0]$. In coordinates
\[
b=X_2/X_1,\qquad c=X_3/X_1,\qquad d=W/X_1,
\]
they are $b=0$, $c=\pm\sqrt{-1}$, and the boundary at infinity is
$d=0$. This proves transversality there as well. Cyclic permutation
gives these descriptions for the other four lines.

Blow up these six strict transforms, writing $\rho:Y\to Y_0$ for the
result and $E_i^{\pm}$ for the new exceptional divisors. Let $D$ be the
strict transform of $D_0$. Every center has codimension two and lies
generically on one boundary component. The blowup formulas give
\[
K_Y=\rho^*K_{Y_0}+\sum_{i,\pm}E_i^{\pm},\qquad
D=\rho^*D_0-\sum_{i,\pm}E_i^{\pm},
\]
and hence $K_Y+D\sim0$.

At a point where a center meets $E_0$ or $W=0$, take local coordinates
$(a,b,c)$ in which the boundary is $ab=0$ and the center is $a=c=0$.
The two blowup charts have equations
\[
c=au:\quad D=\{b=0\},
\qquad
a=cv:\quad D=\{vb=0\}.
\]
Thus $D$ remains simple normal crossings. Away from these points the
same calculation applies with the factor $b$ omitted. Moreover, the
entire exceptional fiber over such a point satisfies $b=0$ and belongs
to $D$. The divisor $b=0$ does not contain the center, so its total
transform equals its strict transform, including this fiber.
It follows that all points lying over the original origin or over
$W=0$ are removed in $Y\setminus D$. Away from the origin, the
coordinate axes meet none of the six centers and remain in the boundary.
Consequently every point of $Y\setminus D$ lies over one of the three
opens $x_jx_k\ne0$ in the affine chart $W\ne0$.

On such an open, the blowup of the origin is an isomorphism and the
four centers on $X_j=0$ or $X_k=0$ are absent. The two remaining centers
have ideals
\[
I_{\pm}=(x_i,x_j\mp\sqrt{-1}\,x_k).
\]
They are comaximal because $2\sqrt{-1}\,x_k$ is a unit. Their product
contains $x_i$, by subtracting the two generators
$x_i(x_j\pm\sqrt{-1}\,x_k)$, and contains $x_j^2+x_k^2$.
All its generators belong to $(x_i,x_j^2+x_k^2)$, so
\[
I_+\cap I_-=I_+I_-=(x_i,x_j^2+x_k^2).
\]
Blowing up this ideal blows up the disjoint union of the two centers.
In the $x_i$-chart its equation is
\begin{equation}\label{eq:blowup_chart}
x_i t=x_j^2+x_k^2.
\end{equation}
The other chart has equation $(x_j^2+x_k^2)s=x_i$, and the strict
transform of $x_i=0$ is $s=0$. Its complement has $s$ invertible and
is the overlap with \eqref{eq:blowup_chart}, where $t=s^{-1}$.
Removing the strict boundary therefore leaves precisely the chart
\eqref{eq:blowup_chart}.

The mutually inverse regular formulas
\[
h=\frac{x_i+t}{x_jx_k},\qquad t=hx_jx_k-x_i
\]
identify this chart with the open subset $x_jx_k\ne0$ of $U_0$.
Indeed, substituting either formula transforms
\eqref{eq:blowup_chart} into $G=0$.
The three opens cover $U_0$, since outside $\Sigma$ at least two
coordinates are nonzero. Their pairwise overlaps lie in $T_0$, where
the displayed formula for $h$ is its initial Laurent expression.
The identifications consequently glue to $Y\setminus D\simeq U_0$.

The vertex $[1:0:0:0]$ lies on none of the centers. It remains a point
where the three boundary components arising from $X_2=0$, $X_3=0$
and $W=0$ meet. Thus $D$ has a zero-dimensional stratum.
Proposition~\ref{prop:cluster_model} shows that $U_0\setminus V$ has
codimension two. The criterion in
\cite[Lemma~1.2 and Remark~1.3]{GHK15a} therefore makes $(Y,D)$ a
minimal model of the log Calabi--Yau variety $V$; the zero-dimensional
stratum gives maximal boundary by \cite[Definition~1.5]{GHK15a}.
\end{proof}

\section{The induced scattering diagram}\label{sec:scattering}

Let $N=\mathbb Z^3$, with standard basis $e_1,e_2,e_3$, and put
$N_{\mathbb R}=N\otimes_{\mathbb Z}\mathbb R$.  The matrix
\eqref{eq:markov_matrix} defines the skew form
$B(a,b)=a^{\mathsf T}Bb$.  Set
\begin{equation}\label{eq:quotient_pairing}
 \delta=(1,1,1),\qquad
 \pi(a_1,a_2,a_3)=(a_1-a_3,a_2-a_3).
\end{equation}
Then $\pi:N\to\mathbb Z^2$ is surjective, its kernel is
$\mathbb Z\delta$. Expanding the pairing gives
\begin{equation}\label{eq:determinant_pairing}
\begin{aligned}
 B(a,b)&=2(a_1b_2-a_1b_3-a_2b_1+a_2b_3+a_3b_1-a_3b_2)\\
 &=2\bigl((a_1-a_3)(b_2-b_3)-(a_2-a_3)(b_1-b_3)\bigr)\\
 &=2\det(\pi(a),\pi(b)).
\end{aligned}
\end{equation}
We use the same notation for the real linear extension of $\pi$.
Its surjectivity and \eqref{eq:determinant_pairing} also give
$\ker B=\mathbb Z\delta$.

Write
\[
 N_{\geq0}=\sum_{i=1}^3\mathbb Z_{\geq0}e_i,
 \qquad N^+=N_{\geq0}\setminus\{0\},
 \qquad |a|=a_1+a_2+a_3\quad(a\in N_{\geq0}).
\]
The commuting variables $Y_1,Y_2,Y_3$ are formal scattering variables;
for $m\in N$, write $Y^m=\prod_iY_i^{m_i}$.  Coefficient series are
completed in
$\widehat A=\mathbb C[[Y_1,Y_2,Y_3]]$ by total degree.  An action on
$Y^m$ takes values in the formal module $Y^m\widehat A$, with the
filtration given by the degree of the increment from $m$.
For $a\in N^+$ define
\begin{equation}\label{eq:charge_derivation}
 D_a(Y^m)=B(a,m)Y^{a+m}.
\end{equation}
Their commutator is given by
\begin{align*}
 [D_a,D_b](Y^m)
 &=\bigl(B(b,m)B(a,b+m)-B(a,m)B(b,a+m)\bigr)Y^{a+b+m}\\
 &=B(a,b)B(a+b,m)Y^{a+b+m}
 =B(a,b)D_{a+b}(Y^m).
\end{align*}
Each $D_a$ raises the increment degree by $|a|$.
The positive-degree completion therefore admits formal exponentials.

We use the classical direct $\mathcal X$ scattering diagram
$\mathfrak D_{\mathcal X}$ of \cite[\S4.3]{DM21}.  Its initial walls
are the hyperplanes
\[
 e_i^{B\perp}=\{\eta\in N_{\mathbb R}:B(e_i,\eta)=0\},
 \qquad i=1,2,3,
\]
with positive crossing automorphisms
\begin{equation}\label{eq:initial_crossing}
 G_i(Y^m)=Y^m(1+Y_i)^{B(e_i,m)}.
\end{equation}
Equivalently,
\[
 G_i=\exp\left(\sum_{k\geq1}
       \frac{(-1)^{k+1}}{k^2}D_{ke_i}\right).
\]
Indeed, the derivation inside the exponential sends $Y^m$ to
$B(e_i,m)Y^m\log(1+Y_i)$ and annihilates $Y_i$.
At a transverse crossing with velocity $v$, the positive operator is
used when $B(e_i,v)<0$; the reverse crossing uses its inverse.
This is the classical limit of the crossing convention in
\cite[\S\S2.2.4, 2.3.2]{DM21}.

For $a\in N$, write
$a^{B\perp}=\{\eta\in N_{\mathbb R}:B(a,\eta)=0\}$.
A wall of primitive charge
$a\in N^+\setminus\mathbb Z\delta$ has a rational polyhedral support
$\mathfrak d\subset a^{B\perp}$ of codimension one in
$N_{\mathbb R}$ and an automorphism
$\exp(\sum_{k\geq1}c_kD_{ka})$, with $c_k\in\mathbb C$.
It is incoming if
$\mathfrak d+\mathbb R_{\geq0}a\subseteq\mathfrak d$,
and outgoing otherwise.  Joints are wall boundaries and
intersections of walls of codimension two in $N_{\mathbb R}$.
There are finitely many nontrivial walls modulo every fixed increment
degree.  Consistency means that the ordered crossing product around
every transverse closed path avoiding the wall boundaries and joints
is the identity.  By \cite[Theorem 2.13]{DM21}, the initial diagram
has a unique consistent completion, up to equality of these products,
obtained by adding outgoing walls.  We will construct a conical
representative in which an outgoing charge $a$ has support
\begin{equation}\label{eq:outgoing_support}
 \pi^{-1}\bigl(-\mathbb R_{\geq0}\pi(a)\bigr)
 =\mathbb R\delta+\mathbb R_{\geq0}(-a).
\end{equation}
The quotient $\pi$ describes the supports.  Monomials retain their
indices in $N$, and
\begin{equation}\label{eq:central_monomial}
 T=Y^\delta=Y_1Y_2Y_3
\end{equation}
has degree three.

The tropicalization of the Markov $\mathcal A$ variety $V$ is the
space on which the broken lines for its dual $\mathcal X$ variety
are defined; here all seed multipliers are one
\cite[Appendix A.4]{GHKK18}.  The diagram above is the induced
$\mathcal X$ diagram specified in
\cite[Construction 7.11, footnote 2]{GHKK18}.
For the coordinate identification, let
$N^*=\operatorname{Hom}(N,\mathbb Z)$, write
$N^*_{\mathbb R}=N^*\otimes_{\mathbb Z}\mathbb R$, and define
\[
 p^*:N\longrightarrow N^*,\qquad
 p^*(a)=B(a,\cdot).
\]
Extend $p^*$ real-linearly and set
$\xi(\eta)=(p^*(\eta),\eta)$.
Its image in $N^*_{\mathbb R}\oplus N_{\mathbb R}$ is the zero set
of the weight map $(\mu,\eta)\mapsto\mu-p^*(\eta)$.
On the lattices, the weight map is split by $\mu\mapsto(\mu,0)$, so its kernel
$\xi(N)$ is saturated. The cone of principal charges is generated
by the $\xi(e_i)$ and projects to the zero cone in the quotient by
$\xi(N_{\mathbb R})$. This cone is strongly convex, as required in
\cite[Lemma 2.12]{DM21}. That lemma supplies an equivalent consistent
representative in which the boundaries of walls restricting to
codimension one meet $\xi(N_{\mathbb R})$ in codimension at least two,
and constructs the induced diagram. Its classical theta functions
are identified with the GHKK construction by
\cite[\S4.4, Lemma 4.6 and Proposition 4.8]{DM21}.
In GHKK's max-plus coordinate $n$, the graph map is
$\xi^T(n)=(-p^*(n),-n)$, so $n=-\eta$ under this identification.

In the initial seed, the monomial valuation with weights
$\eta=(\eta_1,\eta_2,\eta_3)$ assigns to a Laurent polynomial the
minimum of the weights of its nonzero monomials.  Hence
\begin{equation}\label{eq:tropical_function}
 F(\eta)=h^{\mathrm{trop}}(\eta)
 =2\min(\eta_1,\eta_2,\eta_3)-\eta_1-\eta_2-\eta_3.
\end{equation}
Write $h^T$ for GHKK's tropicalization in the max-plus coordinates.
The conventions of \cite[\S2]{GHKK18} give
\begin{equation}\label{eq:tropical_sign}
 h^T(n)=F(-n),\qquad
 d(F\circ(-\operatorname{id}))_{-\eta}(-m)=dF_\eta(m)
\end{equation}
where the differential exists.  Thus the differential evaluations on
decoration vectors agree in the two coordinate conventions.
Also,
\begin{equation}\label{eq:central_translation}
 F(\eta+t\delta)=F(\eta)-t\qquad(t\in\mathbb R).
\end{equation}
The tropical function is consequently considered on the full space
$N_{\mathbb R}$.

\section{A wall of the Markov diagram}\label{sec:wall}

\begin{proposition}\label{prop:wall}
The diagram $\mathfrak D_{\mathcal X}$ has a conical representative
whose total crossing automorphism on the half-wall
$\eta_1<\eta_2=\eta_3$, in a direction $v$ with $B(e_1,v)<0$, is
\begin{equation}\label{eq:wall_function}
 Y^m\longmapsto Y^m\Phi_1^{B(e_1,m)},\qquad
 \Phi_1=\frac{(1+Y_1)(1+Y_1T^2)}{(1-Y_1T)^2}.
\end{equation}
\end{proposition}

\begin{proof}
\emph{The coefficient ring.}
Let $S$ be the smooth cubic surface obtained by blowing up two
general points on each toric boundary line of $\mathbb P^2$.
Write $L$ for the pullback of the line class and $E_{ia}$ for the
six exceptional classes, where $1\leq i\leq3$ and $1\leq a\leq2$.
These classes form a basis of $\operatorname{Pic}(S)$, and the
strict boundary components have classes
$D_i=L-E_{i1}-E_{i2}$.
Use the toric rays
\[
 v_1=(1,0),\qquad v_2=(0,1),\qquad v_3=(-1,-1)
\]
and the piecewise linear lift
\[
 \varphi:\mathbb R^2\longrightarrow
 \operatorname{Pic}(S)\otimes_{\mathbb Z}\mathbb R,\qquad
 \varphi(a,b)=\max(0,-a,-b)L.
\]
Thus $\varphi(v_1)=\varphi(v_2)=0$ and $\varphi(v_3)=L$.
Let $E=\bigoplus_{i,a}\mathbb ZE_{ia}$.
Every effective curve class on $S$ lies in
$\mathbb Z_{\geq0}L\oplus E$: its coefficient of $L$ is the degree
of its pushforward to $\mathbb P^2$. Conversely, $L$ is effective,
so adjoining the exceptional classes and their negatives gives
exactly $\mathbb Z_{\geq0}L\oplus E$. This is the exceptional
localization used in the toric comparison.
The monoid used in the toric comparison of
\cite[Theorem 3.33]{GHK15b} is, in this case,
\[
 Q=\{((a,b),kL+e): a,b,k\in\mathbb Z,\ e\in E,
                   \ k\geq\max(0,-a,-b)\}.
\]
Its units are the elements $(0,e)$, $e\in E$.
For an exponent $q\in\mathbb Z^2\oplus\operatorname{Pic}(S)$,
write $z^q$ for the corresponding formal monomial; for a divisor
class $C$, abbreviate $z^{(0,C)}$ to $z^C$.
Set $\bar X_i=z^{(v_i,\varphi(v_i))}$.
The correspondence
\[
 (a,b,k)\longmapsto(a+k,b+k,k)
\]
identifies the quotient $Q/E$ with $\mathbb Z_{\geq0}^3$.
Its inverse sends $(n_1,n_2,n_3)$ to
$(n_1-n_3,n_2-n_3,n_3)$.  Therefore
\begin{equation}\label{eq:cubic_coefficient_ring}
 \mathbb C[Q]
 =\mathbb C[z^{\pm E_{ia}}][\bar X_1,\bar X_2,\bar X_3],
 \qquad \mathfrak m_Q=(\bar X_1,\bar X_2,\bar X_3).
\end{equation}
We complete this ring in $\mathfrak m_Q$.
In particular,
\begin{equation}\label{eq:toric_product}
 \bar X_1\bar X_2\bar X_3=z^L.
\end{equation}

Introduce six independent variables $A_{ia}$ and define
\begin{equation}\label{eq:free_embedding}
 \alpha(A_{ia})=z^{-E_{ia}}\bar X_i.
\end{equation}
For a monomial $\prod_{i,a}A_{ia}^{n_{ia}}$, the coefficient of
$E_{ia}$ in the exponent of its image is $-n_{ia}$.
Thus $\alpha$ is injective on monomials and on their polynomial
algebra.  The $\mathfrak m_Q$-order of its image is
$\sum_{i,a}n_{ia}$, exactly its total degree.
Distinct source monomials have distinct images, so a nonzero
polynomial and its image have the same lowest degree.
Consequently $\alpha$ extends to a strict injective homomorphism
\[
 \mathbb C[[A_{11},A_{12},A_{21},A_{22},A_{31},A_{32}]]
 \lhook\joinrel\longrightarrow\widehat{\mathbb C[Q]}.
\]
Here strictness means that the inverse image of
$\mathfrak m_Q^d\widehat{\mathbb C[Q]}$ is the ideal of series of
total degree at least $d$.

The proof of \cite[Theorem 3.33]{GHK15b} constructs the consistent
diagram first over the free monoid generated by six symbols with
spatial projections $v_i$, and then applies precisely the map
\eqref{eq:free_embedding}.  The incoming functions are
\[
 \prod_{a=1}^2(1+A_{ia})\qquad\text{on }\mathbb R_{\geq0}v_i.
\]
The injection and strictness just proved identify every outgoing
function with a unique series in these six variables.
By \cite[Definition 3.24, Theorem 3.25]{GHK15b}, the image is also
the toric pushforward of the canonical scattering diagram of $S$.

\emph{Pairing the incoming variables.}
Define
\[
 \sigma:\mathbb C[[A_{11},A_{12},A_{21},A_{22},A_{31},A_{32}]]
 \longrightarrow\widehat A,
 \qquad A_{ia}\longmapsto Y_i.
\]
The exponent map is
$(n_{ia})\mapsto(n_{i1}+n_{i2})_{i=1}^3$.
It preserves total degree, and the inverse image of
$(n_1,n_2,n_3)$ has $\prod_i(n_i+1)$ elements.
Each target coefficient is therefore a finite sum, so $\sigma$ is
well defined and continuous.
A planar wall with function $f$ and primitive normal $\nu$ multiplies both
$A_{i1}$ and $A_{i2}$ by the same power
$f^{\langle\nu,v_i\rangle}$, since their spatial projections agree.
Thus $\sigma$ commutes with the wall actions and with every
finite-degree ordered crossing product.
Passing to the inverse limit preserves consistency.
The specialized incoming functions are $(1+Y_i)^2$.
The surface $S$ remains fixed throughout this coefficient specialization.

\emph{The cubic-surface formula.}
The ray in the interior of the cone between the second and third
boundary rays maps under the toric comparison to
$\mathbb R_{\geq0}(v_2+v_3)=\mathbb R_{\geq0}(-v_1)$.
On this cone the monomial transport is the isomorphism in
\cite[(3.7)]{GHK15b}; the interior ray uses the first clause of
\cite[Definition 3.24]{GHK15b}.
The cyclic version of \cite[(2.2)]{GHKS22} gives its function
\begin{equation}\label{eq:cubic_wall}
 f_{\mathrm{cub}}=
 \frac{\displaystyle\prod_{j=1}^8
 (1+z^{D_1+L_{1j}}\bar X_2^{-1}\bar X_3^{-1})}
 {(1-z^{D_2+D_3+2D_1}\bar X_2^{-2}\bar X_3^{-2})^4}.
\end{equation}
The eight line classes $L_{1j}$ occurring here are listed in the
proof of \cite[Proposition 2.4]{GHKS22}:
\begin{align*}
 &E_{11},\ E_{12},\\
 &L-E_{2a}-E_{3b}\qquad(a,b\in\{1,2\}),\\
 &2L-E_{1a}-E_{21}-E_{22}-E_{31}-E_{32}
       \qquad(a\in\{1,2\}).
\end{align*}
By \eqref{eq:toric_product}, the numerator monomial for a class $C$
in this list equals
\[
 z^{D_1+C}\bar X_2^{-1}\bar X_3^{-1}
 =z^{C-E_{11}-E_{12}}\bar X_1.
\]
The corresponding inverse images under $\alpha$ are as follows;
each row is read for all indicated values of $a,b$.
\begin{center}
\small
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}llc@{}}
\toprule
Class $C$ & Free monomial & Degree\\
\midrule
$E_{11}$ & $A_{12}$ & $1$\\
$E_{12}$ & $A_{11}$ & $1$\\
$L-E_{2a}-E_{3b}$ & $A_{11}A_{12}A_{2a}A_{3b}$ & $4$\\
$2L-E_{1a}-E_{21}-E_{22}-E_{31}-E_{32}$
 & $A_{11}A_{12}A_{1a}A_{21}A_{22}A_{31}A_{32}$ & $7$\\
\bottomrule
\end{tabular}
\end{center}
For example, in the degree-four row the image of the free
monomial is
\[
 z^{-E_{11}-E_{12}-E_{2a}-E_{3b}}
       \bar X_1^2\bar X_2\bar X_3
 =z^{L-E_{11}-E_{12}-E_{2a}-E_{3b}}\bar X_1.
\]
For the degree-seven row, its image has toric part
$\bar X_1^3\bar X_2^2\bar X_3^2=z^{2L}\bar X_1$
and exceptional exponent
$-E_{11}-E_{12}-E_{1a}-E_{21}-E_{22}-E_{31}-E_{32}$,
as required.
The denominator monomial in \eqref{eq:cubic_wall} is
\begin{align*}
 &z^{D_2+D_3+2D_1}\bar X_2^{-2}\bar X_3^{-2}\\
 &\qquad
 =z^{2L-2E_{11}-2E_{12}-E_{21}-E_{22}-E_{31}-E_{32}}
       \bar X_1^2\\
 &\qquad
 =\alpha(A_{11}^2A_{12}^2A_{21}A_{22}A_{31}A_{32}).
\end{align*}
It has degree eight, so one minus this monomial is invertible
in the completed ring.  These identities place every factor of
\eqref{eq:cubic_wall} in the six-variable completion.

After applying $\sigma$, the eight numerator monomials are
$Y_1$ twice, $Y_1T$ four times, and $Y_1T^2$ twice;
the denominator monomial is $Y_1^2T^2$.
Write $f_{\mathrm{pl}}=\sigma(\alpha^{-1}(f_{\mathrm{cub}}))$.
Then
\begin{align}\label{eq:planar_square}
 f_{\mathrm{pl}}
 &=\frac{(1+Y_1)^2(1+Y_1T)^4(1+Y_1T^2)^2}
          {(1-Y_1^2T^2)^4}\notag\\
 &=\left(\frac{(1+Y_1)(1+Y_1T^2)}{(1-Y_1T)^2}\right)^2.
\end{align}
The second equality follows from
$1-Y_1^2T^2=(1-Y_1T)(1+Y_1T)$; all factors being cancelled
have constant term one.

\emph{Identification with the direct diagram.}
Each specialized coefficient retains its full exponent in
$N_{\geq0}$.
Every nonconstant monomial on an outgoing planar wall has nonzero
spatial projection in the ray opposite its support
\cite[Definition 3.21]{GHK15b}. Products preserve this property,
so it also holds for the logarithm of the wall function.
Suppose a logarithmic term on a planar wall is $c_aY^a$ with
$\pi(a)=\ell v$, where $v\in\mathbb Z^2$ is primitive and
$\ell\in\mathbb Z_{>0}$.
The normal $\det(v,\cdot)$ annihilates the spatial projections of
the monomials in this wall function.  For this orientation, the
term's contribution to the logarithm of the crossing automorphism
acts on $Y^m$ by
\begin{equation}\label{eq:charge_splitting}
 c_a\det(v,\pi(m))Y^{a+m}=\frac{c_a}{2\ell}D_a(Y^m).
\end{equation}
Charges on one planar ray pair to zero under $B$, so their
derivations commute.  Group the logarithm by primitive rays of
$N^+$ and exponentiate each group.  This produces full-charge
walls, preserves the total crossing, and has only finitely many
terms below every degree.  Lift the supports by $\pi^{-1}$.
Each outgoing support is \eqref{eq:outgoing_support}, a rational
cone of codimension one in $N_{\mathbb R}$ contained in
$a^{B\perp}$, and its direction is $-a$.
A closed transverse path avoiding $\mathbb R\delta$ projects to
a closed planar path avoiding the origin, with the same ordered
wall crossings.  At each finite degree its product is the planar
product, hence is the identity.  Taking the inverse limit proves
consistency of the lifted operators.

The action is faithful on the Lie algebra generated by the
initial charges.  Indeed, if $a+b\in\mathbb Z\delta$, then
$B(a,b)=B(a,a+b)=0$; hence a bracket with central total charge
vanishes.  The initial charges and all nonzero iterated brackets
therefore have noncentral charge.  For every such $a$ there is an
$m\in N$ with $B(a,m)\ne0$, while distinct charges give distinct
monomial increments in \eqref{eq:charge_derivation}.
Consequently an identity of the lifted operators is also an
identity in the completed scattering group.

On an incoming ray the specialized planar action is
\[
 Y^m\longmapsto
 Y^m(1+Y_i)^{2\det(v_i,\pi(m))}
 =Y^m(1+Y_i)^{B(e_i,m)}.
\]
These are the initial operators \eqref{eq:initial_crossing}.
Splitting each full initial hyperplane into its incoming and
outgoing halves identifies the full-hyperplane presentation with
the incoming-half-wall presentation: both have the same incoming
walls and are completed by outgoing walls.
The uniqueness theorem \cite[Theorem 2.13]{DM21}, which allows
incoming cones as initial walls, identifies the resulting
diagram with $\mathfrak D_{\mathcal X}$.

Finally, $\eta_1<\eta_2=\eta_3$ projects to the outgoing ray
$\mathbb R_{>0}(-v_1)$.  Its primitive planar normal is
$\det(v_1,\cdot)$.  Equations \eqref{eq:determinant_pairing} and
\eqref{eq:planar_square} give
\[
 f_{\mathrm{pl}}^{\det(v_1,\pi(m))}
 =\Phi_1^{B(e_1,m)}.
\]
For the crossing velocity $-e_2$ this normal has value $-1$,
so the positive operator in \eqref{eq:wall_function} applies.
The same orientation is characterized by $B(e_1,v)<0$.
\end{proof}

\begin{lemma}\label{lem:coefficient}
Put $r=e_1+2\delta=(3,2,2)$.
The positive crossing in Proposition~\ref{prop:wall} sends $Y^{e_2}$
to a series in which the coefficient of $Y^{e_2+r}=Y^{(3,3,2)}$
is exactly $2$.
\end{lemma}

\begin{proof}
Since $B(e_1,e_2)=2$, the multiplier is
\[
 \Phi_1^2=(1+Y^{e_1})^2(1+Y^r)^2
                (1-Y^{e_1+\delta})^{-4}.
\]
A term of charge $r$ is determined by nonnegative integers
$a,b,c$ satisfying
\[
 ae_1+b(e_1+\delta)+cr=r.
\]
Its second and first coordinates give, respectively,
\[
 b+2c=2,\qquad a+2b+3c=3,
\]
or equivalently $b+2c=2$ and $a+b+c=1$.
The second equation allows only one nonzero entry, equal to one;
the first then forces $(a,b,c)=(0,0,1)$.
Thus the desired term comes from the linear term of $(1+Y^r)^2$
and the constant terms of the other two factors.  Its coefficient
is $2$, which proves the assertion after multiplication by $Y^{e_2}$.
\end{proof}

\section{A broken line and the failure of convexity}\label{sec:counterexample}

We recall the broken-line convention in the induced diagram
\cite[Construction 7.11 and footnote 2]{GHKK18},
\cite[\S3.1 and \S4.3]{DM21}.
A broken line with endpoint $b$ is a continuous proper piecewise affine map
$\gamma:(-\infty,0]\to N_{\mathbb R}$ with finitely many bends and
$\gamma(0)=b$. Each linear piece carries a nonzero monomial $cY^m$,
and its velocity is $-m$. The initial decoration is $Y^{m_0}$ for a
nonzero $m_0\in N$. At a crossing, the next decoration is a nonzero
term of the image of the preceding decoration under the crossing
automorphism. When several walls have the same supporting hyperplane,
their commuting automorphisms are combined at the crossing. The path
avoids the singular locus of the diagram and crosses the walls it meets
transversely; its endpoint lies off the walls. These conditions are
interpreted in the positive-degree completion.

For a rational conical representative, the singular locus is contained
in a countable union of rational cones of codimension at least two:
the boundaries of walls and their intersections in distinct supporting
hyperplanes. Only finitely many walls are effective at any fixed order.
Selecting a constant term at a crossing leaves the decoration and the
velocity unchanged.

By \cite[Definition 8.2]{GHKK18}, a piecewise linear function is
\emph{min-convex} if, along every broken line directed toward its
endpoint, its differential evaluated on the decoration exponents is
nondecreasing. The differential is evaluated at points where the function
is linear. Equivalently, its derivative on the path velocities is
nonincreasing. The simultaneous change of signs of positions and
exponents described in Section~\ref{sec:scattering} preserves this
condition.

\begin{lemma}\label{lem:broken_line}
Let $r=e_1+2\delta=(3,2,2)$, and put
\[
 q=(\sqrt2,1+\sqrt2,1+\sqrt2),\qquad
 \epsilon=\frac{\sqrt3}{100},\qquad
 b=q-\epsilon(e_2+r).
\]
There is a broken line with endpoint $b$, initial decoration $Y^{e_2}$,
and final decoration $2Y^{e_2+r}$, whose underlying path is
\begin{equation}\label{eq:broken_line}
 \gamma(t)=
 \begin{cases}
 q-(t+\epsilon)e_2,&t\leq-\epsilon,\\[2pt]
 q-(t+\epsilon)(e_2+r),&-\epsilon\leq t\leq0.
 \end{cases}
\end{equation}
\end{lemma}

\begin{proof}
The bend point belongs to the half-wall
$\{\eta_1<\eta_2=\eta_3\}$. The incoming velocity is $-e_2$,
so Proposition~\ref{prop:wall} and Lemma~\ref{lem:coefficient} permit
the change of decoration from $Y^{e_2}$ to $2Y^{e_2+r}$ at $q$.
Both velocities in \eqref{eq:broken_line} are the negatives of the
corresponding decoration exponents.
Since $e_2\ne0$, the norm of $\gamma(t)$ tends to infinity as
$t\to-\infty$; hence $\gamma$ is proper.

We verify the path conditions. The only rational linear hyperplane containing
$q$ is
\[
 H=\{\eta_2=\eta_3\}.
\]
Indeed, a rational relation $\sum_i\lambda_iq_i=0$ gives
\[
 \lambda_2+\lambda_3=0,\qquad
 \lambda_1+\lambda_2+\lambda_3=0
\]
by the independence of $1$ and $\sqrt2$ over $\mathbb Q$.
Thus $\lambda_1=0$ and $\lambda_2=-\lambda_3$. Both $e_2$ and
$e_2+r=(3,3,2)$ are transverse to $H$.

Let $J$ be a rational cone of codimension at least two, and let
$v$ be either of these two direction vectors. If the line
$q+\mathbb Rv$ met $J$, then
\[
 q\in\operatorname{span}_{\mathbb R}(J,v).
\]
This span is a rational subspace of dimension at most two. A rational
linear hyperplane containing it would contain $q$, hence would equal $H$.
It would also contain $v$, contrary to transversality. The two supporting
lines therefore avoid the singular locus. If one of them met a wall
nontransversely, its direction would belong to the wall's rational
linear supporting hyperplane. That hyperplane would then contain both $q$ and
$v$, giving the same contradiction. Every encountered wall is crossed
transversely.

The endpoint lies in no rational linear hyperplane. A relation
$\sum_i\lambda_ib_i=0$, with $\lambda_i\in\mathbb Q$, expands as
\[
 (\lambda_2+\lambda_3)
 +(\lambda_1+\lambda_2+\lambda_3)\sqrt2
 -\frac{3\lambda_1+3\lambda_2+2\lambda_3}{100}\sqrt3=0.
\]
The numbers $1,\sqrt2,\sqrt3$ are linearly independent over
$\mathbb Q$. Indeed, squaring
$c_0+c_1\sqrt2=-c_2\sqrt3$ for rational $c_0,c_1,c_2$ gives
$c_0c_1=0$; if $c_2\ne0$, the alternatives force either
$(c_0/c_2)^2=3$ or $(c_1/c_2)^2=3/2$, both impossible over $\mathbb Q$.
Thus $c_2=0$, and then $c_0=c_1=0$.
All three coefficients in the displayed relation therefore vanish.
These equations give
$\lambda_1=\lambda_2=\lambda_3=0$. Hence $b$ is off every wall.

At all crossings other than $q$, choose the constant term of the
crossing factor. Each finite-order diagram has finitely many walls,
and the two lines meet each supporting hyperplane at most once.
The choices are therefore well defined at every degree bound at least
seven. The coefficient of the charge-$r$ term is exactly two in the
complete crossing operator, so these choices agree as the truncation
order increases. They define the stated broken line in the completed
diagram, with one bend.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Propositions~\ref{prop:cluster_model} and \ref{prop:logcy} establish
the asserted geometric properties of $V$ and the regularity of $h$.
Consider the broken line of Lemma~\ref{lem:broken_line}.
On its incoming ray, write $\eta=q+se_2$, with $s\geq0$. Then
\[
 \eta_2-\eta_1=1+s,\qquad \eta_3-\eta_1=1.
\]
On the outgoing segment, write $\eta=q-s(e_2+r)$, with
$0\leq s\leq\epsilon$. Then
\[
 \eta_2-\eta_1=1,\qquad \eta_3-\eta_1=1+s.
\]
Thus the first coordinate is strictly smallest along both pieces.
The tropicalization \eqref{eq:tropical_function} is consequently
linear in a neighborhood of the whole path, with
\[
 F(\eta)=\eta_1-\eta_2-\eta_3,
 \qquad dF=(1,-1,-1).
\]
Its evaluations on the two decoration exponents are
\begin{equation}\label{eq:slope_failure}
 dF(e_2)=-1,\qquad dF(e_2+r)=3-3-2=-2.
\end{equation}
They strictly decrease at the bend, whereas min-convexity requires
them to be nondecreasing. Equivalently, the derivatives on the path
velocities increase from $1$ to $2$. Therefore $h^{\mathrm{trop}}$
is not min-convex. Since $h$ is a nonzero regular function on the
smooth log Calabi--Yau variety $V$ with maximal boundary, this is a
counterexample to \cite[Conjecture 8.11]{GHKK18}.
\end{proof}

\begin{corollary}\label{cor:seedwise}
The function $h^{\mathrm{trop}}$ is min-convex in the ordinary linear
structure of every seed. Thus convexity in every seed and convexity
along broken lines are distinct conditions.
\end{corollary}

\begin{proof}
Fix a seed $s$, with coordinates $x_{1;s},x_{2;s},x_{3;s}$.
For a monomial valuation $v$, put $\eta_i=v(x_{i;s})$.
Equation~\eqref{eq:h_every_seed} gives
\[
 h^{\mathrm{trop}}(\eta)=
 \min_{1\leq i\leq3}
 \bigl(2\eta_i-\eta_1-\eta_2-\eta_3\bigr).
\]
It is a minimum of three linear functions, hence is min-convex in
the ordinary sense of \cite[Definition--Lemma 8.1]{GHKK18}.
Theorem~\ref{thm:main} supplies the failure along broken lines.
\end{proof}


\begin{thebibliography}{CMMM26}

\bibitem[CMMM26]{CMMM26}
Man-Wai Cheung, Timothy Magee, Travis Mandel and Greg Muller,
\emph{Valuative independence and cluster theta reciprocity},
preprint, arXiv:2505.09585v2, May 21, 2026.
\url{https://arxiv.org/abs/2505.09585v2}.

\bibitem[CMN22]{CMN22}
Man-Wai Cheung, Timothy Magee and Alfredo N\'ajera Ch\'avez,
\emph{Compactifications of cluster varieties and convexity},
International Mathematics Research Notices \textbf{2022} (2022),
no.~14, 10858--10911.
doi:~\href{https://doi.org/10.1093/imrn/rnab030}{\nolinkurl{10.1093/imrn/rnab030}}.
Erratum, ibid., 11202,
doi:~\href{https://doi.org/10.1093/imrn/rnab245}{\nolinkurl{10.1093/imrn/rnab245}}.

\bibitem[DM21]{DM21}
Ben Davison and Travis Mandel,
\emph{Strong positivity for quantum theta bases of quantum cluster algebras},
Inventiones Mathematicae \textbf{226} (2021), 725--843.
doi:~\href{https://doi.org/10.1007/s00222-021-01061-1}{\nolinkurl{10.1007/s00222-021-01061-1}}.

\bibitem[FG06]{FG06}
Vladimir Fock and Alexander Goncharov,
\emph{Moduli spaces of local systems and higher Teichm\"uller theory},
Publications Math\'ematiques de l'IH\'ES \textbf{103} (2006), 1--211.
doi:~\href{https://doi.org/10.1007/s10240-006-0039-4}{\nolinkurl{10.1007/s10240-006-0039-4}}.

\bibitem[FZ02]{FZ02}
Sergey Fomin and Andrei Zelevinsky,
\emph{Cluster algebras I: Foundations},
Journal of the American Mathematical Society \textbf{15} (2002),
no.~2, 497--529.
doi:~\href{https://doi.org/10.1090/S0894-0347-01-00385-X}{\nolinkurl{10.1090/S0894-0347-01-00385-X}}.

\bibitem[FM26]{FM26}
Juan Bosco Fr\'ias-Medina and Timothy Magee,
\emph{Fundamentals of broken line convex geometry},
preprint, arXiv:2407.02427v2, January 15, 2026.
\url{https://arxiv.org/abs/2407.02427v2}.

\bibitem[GHK15a]{GHK15a}
Mark Gross, Paul Hacking and Sean Keel,
\emph{Birational geometry of cluster algebras},
Algebraic Geometry \textbf{2} (2015), no.~2, 137--175.
doi:~\href{https://doi.org/10.14231/AG-2015-007}{\nolinkurl{10.14231/AG-2015-007}}.

\bibitem[GHK15b]{GHK15b}
Mark Gross, Paul Hacking and Sean Keel,
\emph{Mirror symmetry for log Calabi--Yau surfaces I},
Publications Math\'ematiques de l'IH\'ES \textbf{122} (2015), 65--168.
doi:~\href{https://doi.org/10.1007/s10240-015-0073-1}{\nolinkurl{10.1007/s10240-015-0073-1}}.

\bibitem[GHKK18]{GHKK18}
Mark Gross, Paul Hacking, Sean Keel and Maxim Kontsevich,
\emph{Canonical bases for cluster algebras},
Journal of the American Mathematical Society \textbf{31} (2018),
no.~2, 497--608.
doi:~\href{https://doi.org/10.1090/jams/890}{\nolinkurl{10.1090/jams/890}}.

\bibitem[GHKS22]{GHKS22}
Mark Gross, Paul Hacking, Sean Keel and Bernd Siebert,
\emph{The mirror of the cubic surface},
in \emph{Recent Developments in Algebraic Geometry:
To Miles Reid for his 70th Birthday},
London Mathematical Society Lecture Note Series, vol.~478,
Cambridge University Press, 2022, pp.~150--182.
doi:~\href{https://doi.org/10.1017/9781009180849.006}{\nolinkurl{10.1017/9781009180849.006}}.

\bibitem[KWY26]{KWY26}
Sean Keel, Logan White and Tony Yue Yu,
\emph{Log Calabi--Yau mirror symmetry and non-archimedean disks},
preprint, arXiv:2411.04067v2, July 10, 2026.
\url{https://arxiv.org/abs/2411.04067v2}.

\bibitem[KY23]{KY23}
Sean Keel and Tony Yue Yu,
\emph{The Frobenius structure theorem for affine log Calabi--Yau varieties
containing a torus},
Annals of Mathematics (2) \textbf{198} (2023), no.~2, 419--536.
doi:~\href{https://doi.org/10.4007/annals.2023.198.2.1}{\nolinkurl{10.4007/annals.2023.198.2.1}}.

\bibitem[Man16]{Man16}
Travis Mandel,
\emph{Tropical theta functions and log Calabi--Yau surfaces},
Selecta Mathematica (N.S.) \textbf{22} (2016), 1289--1335.
doi:~\href{https://doi.org/10.1007/s00029-015-0221-y}{\nolinkurl{10.1007/s00029-015-0221-y}}.

\bibitem[Zho20]{Zho20}
Yan Zhou,
\emph{Cluster structures and subfans in scattering diagrams},
SIGMA \textbf{16} (2020), Paper No.~013, 35~pp.
doi:~\href{https://doi.org/10.3842/SIGMA.2020.013}{\nolinkurl{10.3842/SIGMA.2020.013}}.

\end{thebibliography}
\end{document}